\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=.92in,bottom=.95in]{geometry}
\usepackage{graphicx,xcolor,fancyhdr}
\definecolor{hallink}{HTML}{244A50}
\usepackage[hidelinks]{hyperref}
\newcommand{\plate}[4]{\begin{figure}[htbp]\centering
   \includegraphics[width=.985\linewidth]{figures/#1.pdf}
   \caption{\small\textbf{#2.} #3}\label{#4}\end{figure}}

\newcommand{\Byline}{Mark Gladden - Astra 6.2}
\hypersetup{pdftitle={Hall topology from transition probabilities and density triangles},pdfauthor={Mark Gladden - Astra 6.2}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newcommand{\T}{\mathbb T}\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}\newcommand{\cO}{\mathcal O}
\DeclareMathOperator{\tr}{tr}\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}\DeclareMathOperator{\diag}{diag}\DeclareMathOperator{\divis}{div}
\renewcommand{\Re}{\operatorname{Re}}\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\av}[1]{\left\langle #1\right\rangle_k}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}\newtheorem{lemma}[theorem]{Lemma}
\title{\vspace*{-2.7em}\bfseries\color{hallink}Hall topology from transition probabilities\\and density triangles}\author{\Byline\\[2pt]\small EQP.ai research laboratory}\date{}
\begin{document}
\maketitle
\begin{abstract}
For a real-analytic Bloch line on a two-dimensional torus, a single nonzero reference intensity fixes Chern parity. Its complex zero divisor gives all compatible integers among real-analytic realizations of arbitrary finite orbital dimension. Four-orbital finite-range models realize any equal-parity pair with identical all-band transition probabilities. If both analytic lines span at most three orbitals, the pair kernel fixes the absolute Chern number. We prove a sharp higher-dimensional rigidity criterion and rigidity for smooth cubic ray closures in four orbitals. In any finite dimension, labeled real triangles fix analytic Berry curvature up to one global sign. Ordinary three-density measurements instead average over the starting momentum. For a filled line, the real part of the equal-time third cumulant is an average of nonnegative Gram determinants, giving curvature and orbital-span tests. Smooth three-orbital models with Chern numbers two and zero agree in scalar spectroscopy and the full equal-time third cumulant. A different smooth three-orbital pair hides opposite parity with almost-exponential hopping. Its finite-range regularization has exponentially small but nonzero probability leakage detectable on one anchored line.
\end{abstract}

\section{What is actually measured?}\label{sec:intro}
A scalar density probe may resolve the energy of an excitation without resolving its internal orbital amplitudes. Consider a crystal with four orbitals at the same cell position. If its Bloch eigenvectors factor into two spinors, conjugating just the second spinor changes none of its transition probabilities. In a filled band the two spinors can each carry one Hall quantum. After conjugation their Chern numbers cancel. Not even the entire frequency-dependent scalar density response distinguishes the resulting insulators. A labeled three-state interference experiment can distinguish them. Whether a third \emph{density} measurement does so is a different question.

Write $\T^2=(\R/2\pi\Z)^2$, with orientation $dk_x\wedge dk_y$, and use a fixed orthonormal cell basis. For an isolated line let $P_k$ be the periodic orthogonal projector, $L=\im P$, and set
\begin{equation}
 \Omega_P=i\tr P[\partial_xP,\partial_yP],\qquad
 C(P)=\frac{1}{2\pi}\int_{\T^2}\Omega_P\,d^2k . \label{eq:C}
\end{equation}
Momenta are labeled and are not reparametrized. We distinguish four inputs:
\begin{itemize}\setlength{\itemsep}{1.5pt}\setlength{\parskip}{0pt}
\item A single reference intensity $f(k)=e^\dagger P_ke$, for one fixed unit vector. A single row of the pair kernel is such an intensity.
\item The resolved pairs $K(k,l)=\tr P_kP_l$, or, when explicitly stated, \emph{all} pairs $K_{ab}(k,l)=\tr P_a(k)P_b(l)$ with ordered band labels and their energies.
\item The labeled real triangles $\Re B(k,l,m)$ with $B(k,l,m)=\tr P_kP_lP_m$. Repeated vertices recover $K(k,l)=B(k,l,l)$. Keeping the base point is stronger than taking a translation average.
\item Ordinary cell-charge correlators, with density vertex equal to the identity on internal orbitals. Their momenta are transfers and the starting Bloch momentum is summed. A current vertex, an orbital-selective form factor, and a projected density are not this observable.
\end{itemize}
Overlap nodes can already constrain topology~\cite{nodes}. Product Chern Hamiltonians~\cite{product} and non-Wigner finite qutrit ensembles~\cite{finite} are also known; neither statement alone compares the full labeled eigenframes of periodic bands with different $|C|$. Our construction uses a Kronecker sum with separately ordered energy bands, rather than a product Hamiltonian. A band may span $d$ fixed orbitals even though it has rank one at every $k$. Rigidity below means one fixed unitary or antiunitary on the \emph{essential} ray spans, not a momentum-dependent change of basis.

Here is the route through the results. Section~\ref{sec:four} constructs the finite-range ambiguity and identifies every realization of its powered fidelity law. Section~\ref{sec:row} recovers the parity obstruction without counting isolated zeros. Section~\ref{sec:rigid} recovers a complex incidence section from its symmetrized zero divisor and uses restricted hyperplane sections to prove rigidity, including the three-orbital threshold. Section~\ref{sec:density} compares real labeled triangles with the contact and exchange terms in the physical cumulant. Section~\ref{sec:span} extracts orbital dimension from collinear density data and one-cell fluctuations. Sections~\ref{sec:smooth} and \ref{sec:local} show exactly where the analytic restrictions enter. One construction preserves even the measured third cumulant, the other changes parity with controlled locality. They are different constructions.

\section{A four-orbital calibration and a power-kernel classification}\label{sec:four}
Use the two-level lattice Hamiltonian of Qi, Wu and Zhang~\cite{qwz},
\[
 h(k)=\sin k_x\,\sigma_x+\sin k_y\,\sigma_y+
 (-1+\cos k_x+\cos k_y)\sigma_z=d(k)\cdot\sigma .
\]
Its norm $r$ satisfies $r^2=1+2(1-\cos k_x)(1-\cos k_y)$, hence $1\le r\le3$. The lower projector is $p=(I-\hat d\cdot\sigma)/2$. Substituting the Pauli relations in \eqref{eq:C} gives the degree of $\hat d$. The north pole is regular and its only preimage $(0,0)$ has positive orientation. Thus $C(p)=1$; in particular the lower rays cover $\PP^1$.

\begin{proposition}\label{th:four}
Two nearest-neighbor four-orbital models have identical ordered eigenvalues and $K_{ab}(k,l)$ for every band and momentum pair, but filled lowest lines of Chern numbers $2$ and $0$. More generally every two integers $c,c'$ of the same parity admit such identical data with a finite-range, four-orbital, indirectly gapped realization.
\end{proposition}
\begin{proof}
First take $H=3h\otimes I+2I\otimes h$ and $\widetilde H=3h\otimes I+2I\otimes\bar h$. The bar conjugates entries at the same $k$. The four bands have energies $(-5r,-r,r,5r)$, so $\mu=-4$ lies in a common gap. Eigenrays are products and each probability is the product of the two spinor probabilities. The second probability is unchanged by conjugation. Addition of first Chern classes and $c_1(\bar L)=-c_1(L)$ give $2$ and $0$. This is not a direct sum of conducting layers: the coefficient matrices $3\sigma_i\otimes I+2I\otimes\sigma_i^{(*)}$ and their commutators separate the two copies of each Pauli generator (coefficient pairs $(3,2)$ and $(9,\pm4)$). The generated algebra has scalar commutant.

For arbitrary $c,c'$ put $a=(c+c')/2$, $b=(c-c')/2$, and use $h_j(k)=h(j k_x,k_y)$, of lower Chern number $j$, including zero. To separate the four bands globally choose a positive polynomial multiplier $p_0$ on $[1,9]$ such that $|p_0(t)\sqrt t-1|<1/20$, by uniform approximation to $t^{-1/2}$. Combine $p_0(h_a^2)h_a$ and $p_0(h_b^2)h_b$ with weights $1$ and $3/2$ in a Kronecker sum. The four energy windows about $\pm1\pm3/2$ have half-width at most $1/8$ and are disjoint. The symbols are trigonometric polynomials, and all equalities of measured data between the two models are exact. The Chern numbers are $a+b$ and $a-b$.
\end{proof}

In the free-fermion spectral representation of scalar cell charge each line contributes
\[
 f_\mu(E_{ak})[1-f_\mu(E_{b,k+q})]K_{ab}(k,k+q)
 \delta\!\left(\omega-E_{b,k+q}+E_{ak}\right).
\]
Thus the structure factors and retarded susceptibilities agree term by term at every $q,\omega,T,\mu$, using the same equilibrium filling convention. Their quarter-filled zero-temperature Hall conductances need not agree. An explicit third-order discriminator uses $(0,0),(\pi/2,0),(0,\pi/2)$, where $\hat d$ points along $z,x,y$. The Pauli trace gives $B_{\rm seed}=(1-i)/4$. The two product triangles are $B_{\rm seed}^2=-i/8$ and $|B_{\rm seed}|^2=1/8$. Figure~\ref{fig:product} shows this difference in the complex plane.

\plate{product}{A pair-kernel collision with distinguishable triangles}{For the four-orbital calibration, $z$ is a lower seed spinor. Conjugating one factor preserves every pair probability but reverses its contribution to the occupied Chern number (a). At the three momenta specified in the text, the seed invariant is $(1-i)/4$. Its square (circle) and squared modulus (diamond) are different product-line invariants (b). The values are exact; no momentum average is taken.}{fig:product}

Parallel and antiparallel spin ensembles already exhibit the corresponding equal distances and unequal spans~\cite{gp}. The following result specifies all the realizations of this particular distance law.

\begin{theorem}\label{th:power}
Let $d\ge2$, $m\ge1$ be integers. Assign a pure ray $P_x$ in an arbitrary complex Hilbert space to every $x\in\PP^{d-1}$, with $\tr P_xP_y=|\langle x,y\rangle|^{2m}$ for unit representatives. Then up to one linear isometry of essential spans the assignment is
\[
  x\longmapsto [x^{\otimes r}\otimes\bar x^{\otimes s}],
  \qquad r,s\ge0,\quad r+s=m.
\]
Its span dimension is $\binom{d+r-1}{r}\binom{d+s-1}{s}$. No regularity or covariance is assumed.
\end{theorem}
\begin{proof}
The output projectors and the canonical projectors onto $x^{\otimes m}$ have identical real Hilbert--Schmidt Gram kernels. Sending each canonical projector to its partner therefore preserves the squared norm of every real linear combination and extends linearly to an isometry of real spans. A finite basis of output projectors has finite-dimensional combined range containing every output ray. On the affine chart represented by $(1,z)$ write $M(z)=(1+|z|^2)^mP_x$. Its entries are polynomials in $z,\bar z$ by the real Gram isometry. For a unit vector $e$ spanning the output ray at $z=0$ we have $e^\dagger M(z)e=1$, so $u(z)=M(z)e$ is a polynomial lift and $M=uu^\dagger$ by positive rank one.

Let $A(z,w;y,v)$ be the polynomial expansion of $u(z)^\dagger u(y)$ with the conjugate blocks replaced by independent indeterminates $w,v$. Polarizing the squared fidelity on the real slice gives the polynomial identity
\[
 A(z,w;y,v)A(y,v;z,w)=(1+w\cdot y)^m(1+v\cdot z)^m .
\]
Indeed a complex polynomial vanishing at $w=\bar z,v=\bar y$ vanishes identically, by the invertible change to real and imaginary variables. The two displayed factors are distinct irreducibles. Each is primitive and linear over the rational function field of its coefficient variables. Unique factorization now gives $A=(1+w\cdot y)^r(1+v\cdot z)^s$: its value at the origin fixes the constant and swapping blocks forces $r+s=m$. This is the complex Gram kernel of the asserted polynomial lift. Matching Gram kernels gives a linear isometry of spans. Independence of $z^\alpha\bar z^\gamma$ for $|\alpha|\le r$, $|\gamma|\le s$ gives the dimension. The real Gram isometry also gives continuity of $P_x$, so equality extends over the hyperplane at infinity. Each listed assignment conversely has the required kernel.
\end{proof}
The Chern degree of an already specified bihomogeneous projective lift is classical~\cite[pp.~385--386]{toth}. Here its bidegree and the lift itself are consequences of the probability law. The $m=1$ case is consistent with the nonbijective Wigner theorem~\cite{geher}. The two tensor powers have opposite tautological Chern signs, hence on a projective line the integers form $-m,-m+2,\ldots,m$ up to orientation. In the example $m=d=2$ equal seed rays force equal output rays (fidelity one), and surjectivity reduces its whole band kernel to this theorem. The realizations with $C=2,0,-2$ have respective essential dimensions $3,4,3$.

\section{One reference intensity: parity and the complete converse}\label{sec:row}
\begin{theorem}\label{th:row}
Let $f=e^\dagger P e\not\equiv0$ for a real-analytic finite-dimensional rank-one projector on $\T^2$. Extend $f$ holomorphically to $F$ on a thin periodic complex tube about the torus and let $\tau k=\bar k$. As the finite orbital dimension varies, the Chern integers of real-analytic realizations with precisely this reference intensity are
\[
 \big\{\langle c_1(\cO(D)|_{\T^2}),[\T^2]\rangle:
           D\ge0,\quad D+\tau D=\divis F\big\}.
\]
Here $D$ ranges over effective holomorphic divisors on sufficiently thin $\tau$-invariant periodic tubes about $\T^2$; the tube may depend on the realization. All these integers have the same parity. The construction realizes a prescribed kernel row whenever the reference value at the anchor is one.
\end{theorem}
\begin{proof}
Real analyticity and compactness give a common tube for any two proposed realizations. The extension of $P$ remains a rank-one holomorphic idempotent, with image line $\mathcal L$. Its section $s=Pe$ has norm squared $f$ on the real torus and is not identically zero. Its zero divisor $D$ satisfies $\mathcal L\simeq\cO(D)$. In a local real-analytic unit frame extending holomorphically, $s$ is represented by $a$ and $F=a\,a^\#$, where $a^\#(k)=\overline{a(\bar k)}$. Local nonvanishing frame factors do not affect the divisor. After shrinking uniformly, $D+\tau D=\divis F$. If $D'$ is another split, $\Delta=D-D'$ satisfies $\tau\Delta=-\Delta$. Its positive part $A$ gives $\Delta=A-\tau A$. Transition functions for the two divisor bundles of $A,\tau A$ are conjugate on the real locus. Thus their difference has twice the Chern class of $\cO(A)$.

For the converse place the canonical section $s_D$ of $\cO(D)$ in a local frame with representative $a$. The quotient $F/(a\,a^\#)$ is a holomorphic unit and is positive on the real locus off the zeros, hence everywhere on that locus. These quotients transform as metric coefficients. They equip the restricted line with a real-analytic Hermitian metric such that $\|s_D\|^2=f$. The tube is a product of annuli, hence Stein. Cartan's theorem A~\cite{cartan} supplies global holomorphic sections generating the dual line. Finitely many suffice along the compact torus. Their evaluation map, divided by the analytic positive square root of its fiberwise norm ratio, yields a real-analytic isometric embedding $j$ in a trivial finite-dimensional bundle.

For the original realization, list the entries of $(I-ee^\dagger)P_k$ as a vector $v(k)$. Its squared norm is $\tr P(I-ee^\dagger)P=1-f$. With inner product linear in its second slot define
\[
 u\longmapsto\big(\langle s_D,u\rangle,\; v(k)\otimes j(k)u\big).
\]
This is an isometry of each one-dimensional fiber since the two norm weights sum to one. The first orbital has projection intensity $f$, including where $f=1$. Its image projector is real analytic and its flat parent $I-2P_D$ is gapped with exponentially decaying hopping. No finite-range realization of an arbitrary prescribed split is asserted.
\end{proof}
For each exchanged pair of irreducible components of $\divis F$ choose one of multiplicity $n_i$ and restricted degree $d_i$. A split contributes $(2r_i-n_i)d_i$, $0\le r_i\le n_i$. The forced half of any fixed component contributes zero, since its restricted line is self-conjugate and $H^2(\T^2;\Z)$ has no two-torsion. Components away from the real locus do not affect the class. For $n$ nondegenerate quadratic zeros and no others, the possible integers are exactly $-n,-n+2,\ldots,n$. Around each zero the real-analytic Morse lemma gives $f=x^2+y^2$, whose two complex branches have opposite simple indices. Choose disjoint small real neighborhoods of these points. On their compact complement $f$ is bounded away from zero, so on a sufficiently thin tube the branches near different real zeros are separated. Each exchange can be made independently. This simple count does not apply to arbitrary multiple zeros or real zero curves. For a concrete case, choose the anchor $(\pi,0)$ in the four-orbital calibration, where the lower seed spinor is spin up. The common product row is $[(1-\hat d_z)/2]^2$. Its only zero, at $(0,0)$, is quartic, with leading term $(k_x^2+k_y^2)^2/16$. The section's local index equals its entire Chern integer here: $2$ in the same-handed product, $0$ in the conjugated product.

An isolated finite-range band is real analytic by local resolvent projection, so Proposition~\ref{th:four} and Theorem~\ref{th:row} classify \emph{existence across kernels}: equal parity is necessary and sufficient for some pair with the two specified integers and identical complete pair data. It need not be sufficient for a given kernel. The one-row argument also applies to finite-dimensional isolated ground lines over two boundary twists and, via the exterior line, to determinant intensities for a fixed-rank multiplet. There is no uniform one-row stability: replace $f$ by $f_\epsilon=(1-\epsilon)f+\epsilon$. The global unit vector $(\sqrt{f_\epsilon},\sqrt{1-\epsilon}\,v)$ above has this intensity and generates a trivial analytic line. Smoothness alone allows even an exact single-reference collision for any integers: on the sphere use polar angles $(\Theta(\theta),j\phi)$, with $\Theta$ increasing from $0$ to $\pi$ and flat relative to its endpoint values at both poles. For the projector onto $(\cos(\Theta/2),e^{ij\phi}\sin(\Theta/2))$, the Bloch-sphere map has degree $j$ and the occupied line has $C=-j$ in \eqref{eq:C}. Its north-reference intensity is $\cos^2(\Theta/2)$ for every $j$. Pull back along a smooth degree-one map from the torus. This last argument does not preserve the complete pair kernel.

\section{Rigidity from the complete pair kernel}\label{sec:rigid}
The real Gram isometry in Theorem~\ref{th:power} applies to any family and its competitor. It does not by itself implement a change of Hilbert basis. We now give geometric conditions under which it must do so. For a real-analytic family on a connected real-analytic manifold $M$, take its complex projective column closure $Y\subset\PP^{d-1}$, the Zariski closure of its labeled rays in their essential span. Write $t=\dim_{\C}Y$. This algebraic dimension can exceed the real differential rank of the momentum map. Write $\bar Y$ for the conjugate family of projective row covectors in an orthonormal basis. Write $Y^\vee$ for the dual variety of tangent hyperplanes, not for $\bar Y$.

\begin{theorem}\label{th:rigidity}
Let an arbitrary pure family $Q_k$ realize the complete pair kernel of $P_k$. If $2t>d$, one unitary or antiunitary carries every $P_k$ to $Q_k$. At $d=4,t=2$, if $\dim Y^\vee=2$, nonrigidity requires $\bar Y=Y^\vee$. In the same four-orbital surface case, smoothness of $Y$ and nonrigidity together require that $Y$ be the Segre quadric in \emph{unitary} coordinates. In particular a smooth nondegenerate cubic column surface in $\PP^3$ is rigid, regardless of the fibers of the column projection. Smoothness here refers to the complex algebraic surface, not to a weakening of real analyticity of $P$.
\end{theorem}
\subsection{Recovering one incidence section}
First use the real Gram isometry $O$ from the real span of $P_k$ to that of $Q_k$. This both bounds the essential output dimension and makes the output analytic. Complexification preserves the bilinear form $(A,B)\mapsto\tr AB$. The projective Zariski closure $X$ of the labeled projectors in their complex linear span is irreducible: for homogeneous equations a product vanishing on the labeled family has one factor identically zero by the analytic identity principle. All points of $X$ and $OX$ are projective rank-one matrices since all two-row minors vanish. Use a smooth projective resolution $Z\to X$ over $\C$. The Segre factorization of a rank-one matrix yields regular column and row maps $a,b$ on $Z$ and $a',b'$ after $O$. Their images for $a,b$ are $Y,\bar Y$ by density and projectivity.

On $Z\times Z$ consider the divisor $D$ of $b(x)^Ta(y)$, a nonzero incidence section of $b^*\cO(1)\boxtimes a^*\cO(1)$. Use $\iota$ to exchange factors and $D'$ for the other realization. The product of the two incidence sections in opposite orders is the trace pairing of the two matrix points, as a section of the external product of the matrix hyperplane bundles. The projective linear isomorphism $O$ identifies these bundles and preserves the pairing, so
\begin{equation}
 D+\iota D=D'+\iota D'. \label{eq:inc}
\end{equation}
This equality uses no choices of eigenvector phases or global trivializations.

\begin{lemma}\label{lem:inc}
If $D$ is prime and reduced, the two families are rigidly related. It suffices that $a^{-1}H$ be integral for a general hyperplane in the \emph{row family} $H\in\bar Y$, assuming $t>0$.
\end{lemma}
\begin{proof}
If $D$ and $\iota D$ are distinct, their coefficients in $D'$ are nonnegative integers of sum one by \eqref{eq:inc}; if they coincide the unique coefficient is one. Thus $D'=D$ or $D'=\iota D$. In the first case restrict the external bundle isomorphism associated to the common divisor to slices of the two factors. This identifies the individual factor line bundles. Under these identifications the two sections with the same divisor differ by a nonzero constant: projective connected products have only constant units. Thus the incidence tensors $\sum b_i\otimes a_i$ and $\sum b'_j\otimes a'_j$ agree up to scale. Both coordinate systems on each side are linearly independent, by essentiality. Contracting either tensor with linear functionals in one factor identifies the same subspace of sections in the other. Hence the numbers of coordinates agree, and an invertible matrix $A$ relates the column maps and $A^{-T}$ the row maps projectively. These identities descend to the original labeled points since $Z\to X$ is surjective.

At a Hermitian point with column $u$ and row $\bar u$, the vectors $\overline{Au}$ and $A^{-T}\bar u$ are proportional. Thus $u$ is an eigenvector of $A^\dagger A$. The irreducible $Y$ lies in a finite union of eigenspaces, hence in one, which by essential span must be the full space. Rescaling $A$ yields a unitary. If $D'=\iota D$, start with the original row rather than its column. The resulting isometry on Hermitian points is antiunitary.

For the sufficiency assertion, each fiber of $D\to Z$ is a proper effective hyperplane pullback on $Z$: $Y$ is nondegenerate and positive-dimensional. It has pure codimension one. No component of $D$ can therefore project into a proper closed subset of the first $Z$, by the dimension bound on its fibers. After base change by $b$ a general closed fiber is integral by hypothesis. Generic flatness and the geometric integrality criterion for fibers give a geometrically integral generic fiber, hence a unique dominating component of multiplicity one. A Cartier divisor on a smooth variety has no embedded components. This proves the assertion.
\end{proof}

\subsection{Two tests for integral row sections}
Set $n=d-1$ and $a:Z\to\PP^n$ as above. We detail the restricted generality because ordinary Bertini only provides a general hyperplane of the full dual space.
\begin{proof}[Proof of Theorem~\ref{th:rigidity}]
In the first case $t>n-t+1$. For the inverse images under $a$, the Bertini irreducibility bound of Poonen and Slavov~\cite[Thm.~1.8]{ps} leaves a bad locus of dimension at most $n-t+1$ after removing finitely many linear loci of hyperplanes containing the image of a divisorial component of the fiber-dimension jump set. Our row family is irreducible of dimension $t$ and cannot lie in any of these linear loci: such containment would force every row to annihilate a fixed nonzero column. Consequently a general row has geometrically irreducible inverse image. Multiplicity needs a separate argument. For the embedded $Y$, Benoist's bound for linear sections~\cite[Th.~0.4]{ben} places the locus of sections not geometrically irreducible and generically reduced in dimension at most $n-t+1$. In characteristic zero there is a dense open $V\subset Y_{\rm sm}$ over which $a$ is smooth, by generic smoothness. Exclude hyperplanes containing any divisorial component of $Y\setminus V$, again finitely many proper linear loci. A general row then cuts $Y$ in an irreducible generically reduced section meeting $V$ at a smooth point of the section. Surjectivity and smooth base change give a smooth point of its inverse image. Irreducible support and this point force multiplicity one in the Cartier divisor on smooth $Z$. Lemma~\ref{lem:inc} applies.

For $d=4,t=2$ stratify $Z$ into finitely many smooth locally closed pieces mapping submersively onto smooth parts of image closures $W_i\subseteq Y$. Such pieces are obtained by applying generic smoothness and then Noetherian induction to the discarded sets. If $a^{-1}H$ is singular at $z$, its defining linear equation has zero differential on $T_zZ$, hence on the stratum tangent. The plane $H$ contains the corresponding image tangent space. Therefore all such $H$ lie in the finite union $\bigcup_i W_i^\vee$, including the dual planes of point images. This argument does not require the map $a$ to be finite or its hyperplane bundle to be ample.

For every plane $H$ the inverse image is connected, by the projective connectedness theorem for a proper map with two-dimensional image in $\PP^3$~\cite[Thm.~1.1]{mnp}. A smooth connected divisor is integral. Thus if rigidity fails $\bar Y$ must be contained in one $W_i^\vee$. Every nonempty such dual has dimension at most two, hence equals $\bar Y$. Biduality gives $W_i=(\bar Y)^\vee=\overline{Y^\vee}$. When $\dim Y^\vee=2$ we get $W_i=Y$ and $\bar Y=Y^\vee$. This rules out a curve or point stratum as the obstruction when $\dim Y^\vee=2$, including strata arising from branching or contraction.

If $Y$ is smooth and nondegenerate of degree $e$, then $e\ge2$ and the Gauss map is given by the partial derivatives of its defining equation. Its pullback hyperplane bundle is the ample $\cO_Y(e-1)$, so the map contracts no curves. Its generic degree onto the dual surface is one, since in characteristic zero the tangent hyperplane at a smooth dual point specifies the point of contact by biduality. Intersecting two pulled-back hyperplanes gives $\deg Y^\vee=e(e-1)^2$. Nonrigidity forces equality with the row surface of degree $e$, hence $e=2$. In particular for a cubic the two degrees are $3$ and $12$.

Write a smooth quadric as $u^TSu=0$ with $S=S^T$ invertible. The matrices defining its row and dual quadrics are $\bar S$ and $S^{-1}$. Equality forces $S\bar S=SS^\dagger$ to be a positive scalar multiple of $I$. Takagi factorization then makes $S$ unitarily congruent to a scalar times $I$. The symmetric matrix of $2(u_1u_4-u_2u_3)$ also has all singular values one. Thus the quadric is unitarily equivalent to the decomposable lines in $\C^2\otimes\C^2$.
\end{proof}
For example $S=\diag(1,1,1,2)$ is projectively a quadric but its row $h=(1,0,0,i/\sqrt2)$ has $h^TS^{-1}h=3/4$. This quadric cannot host an ambiguous family with that full closure. For singular nondevelopable $Y$ only the necessary duality condition is claimed. For developables the bidual dimension argument can stop at a curve. Neither self-duality nor containment in a Segre quadric classifies its competitors.

\begin{proposition}\label{th:sharp}
For every $b\ge2$, there are periodic real-analytic lines in dimension $d=2b$ of column dimension $t=b$ with identical full fidelities and Chern numbers $2,0$. Both essential dimensions are $2b$.
\end{proposition}
\begin{proof}
On $k_y=0$ the seed $h$ equals the $y$-axis spin rotation of $\sigma_z$ through $k_x$. Conjugate its lower line by the periodic unitary $e^{ik_x/2}e^{ik_x\sigma_y/2}$. The resulting line $p_*$ is constant there and still has degree one. Embed this spinor isometrically into $\C^2$ and $\C^b$ by the first two columns of their normalized discrete Fourier matrices. The constant lower basis line along the circle has all coordinates nonzero in each embedding. Take real $\lambda_1,\ldots,\lambda_b$ linearly independent over $\mathbb Q$. In the first factor multiply the second coordinate by $e^{i\lambda_1\sin k_x}$; in the second multiply coordinates $2,\ldots,b$ by $e^{i\lambda_j\sin k_x}$, $2\le j\le b$. The resulting lines $L_1,L_2$ still have $C=1$. Compare $L_1\otimes L_2$ and $L_1\otimes\bar L_2$.

On $k_y=0$, in affine torus ratios the joint line has $b$ coordinates proportional to $e^{i\lambda_j s}$, $s=\sin k_x$. No nonzero Laurent polynomial in these coordinates vanishes: distinct monomials give distinct frequencies, and vanishing of an exponential polynomial on an interval forces all coefficients to vanish by the Vandermonde determinant of its derivatives. The same holds when the last $b-1$ signs are reversed. Both column closures are therefore the full Segre variety $\PP^1\times\PP^{b-1}$ of dimension $b$ and essential span $2b$. Product and conjugation give the kernel and integers, and $I-2P$ gives gapped analytic parents. No arbitrary-$b$ finite-range assertion is involved: a simple eigenline of a two-variable Laurent-polynomial symbol has algebraic coordinates on a finite spectral cover and hence column dimension at most two.
\end{proof}

\begin{corollary}\label{th:three}
If two analytic lines on $\T^2$ each span at most three orbitals and have identical complete pair kernels, then $|C|$ agrees. If either has real differential rank two somewhere, a single unitary or antiunitary already identifies the labeled families.
\end{corollary}
\begin{proof}
A column closure equal to $\PP^2$ satisfies Theorem~\ref{th:rigidity} on that side. Apart from constants the remaining closures are curves. Mixed diagonal differentiation of $K$ gives equal Fubini--Study pullback metrics, since $K(k,k+\delta)=1-g_{ij}\delta_i\delta_j+O(|\delta|^3)$. Thus the rank-two locus agrees. Where both curves are smooth and of rank two the maps are real local diffeomorphisms onto open pieces of the curves. Such a patch exists if the rank-two locus is nonempty, as the singular loci are finite. The induced local isometry of Riemannian surfaces is holomorphic or antiholomorphic according to orientation. Conjugate the target in the latter case. In orthonormal bases centered at a reference point use local holomorphic affine lifts $(1,z_i(\xi))$ and $(1,w_j(\xi))$. The reference overlaps give identical squared norms. Polarizing in the complex coordinate $\xi$ (equivalently comparing its power series coefficients) yields equal complex Gram kernels. The resulting isometry of the local spans extends to the essential spaces, since a linear constraint on a patch extends to all of $\T^2$ by analyticity of the projectors. The same principle extends projective equality globally. This is the local curve mechanism of Calabi rigidity~\cite{calabi}. If there is no rank-two point both curvature two-forms vanish identically. In two orbitals, without any analyticity, equality of pair data is equality of the real Bloch-vector Gram matrices $2K-1$. One fixed isometry of the real spans extends to $O(3)$, preserving absolute degree.
\end{proof}
Hence four is the least common orbital bound at which real-analytic pair kernels can hide a change in absolute Hall integer. This lower bound concerns resolved pairs, not spectroscopy already averaged over momenta.

\section{Real triangles and ordinary charge correlations}\label{sec:density}
\begin{proposition}\label{th:locking}
For analytic lines on a connected torus, identical resolved $K$ and identical labeled $\Re B$ imply one global choice $B'=B$ or $B'=\bar B$ on \emph{all} triples. In particular $\Omega_{P'}=\pm\Omega_P$ with the same sign everywhere.
\end{proposition}
\begin{proof}
Since $|B_{123}|^2=K_{12}K_{23}K_{31}$, the imaginary parts $I,I'$ obey $(I'-I)(I'+I)=0$. These are real-analytic functions on the connected triple torus. Unless one factor vanishes identically, the other vanishes on an open set and hence identically. This stays valid through zeros. In a local normalized frame $u$, set $w_j=(1-P)\partial_j u$, $\mathcal Q_{ij}=\langle w_i,w_j\rangle$. For $(k,k+ta,k+tb)$ the imaginary part starts with $t^2\Im\langle w_a,w_b\rangle=-(t^2/2)(a\wedge b)\Omega_P$. Applying the same sign to these small triangles gives the curvature assertion and $|C(P')|=|C(P)|$ after integration. When both imaginary parts vanish identically, either choice gives zero curvature.
\end{proof}
Full complex labeled invariants underlie projective geometry reconstructions~\cite{ap,chien}. The comparison above only fixes the lost imaginary signs from real triangles and moduli under analyticity. To see what a charge measurement knows, put $D_q=e^{-iqX}$ and let $\rho_q=\sum_R e^{-iqR}\sum_\alpha n_{R\alpha}$ on a periodic lattice of $N$ cells. These unprojected density operators commute. Write $S_3(q,p)=N^{-1}\langle\rho_q\rho_p\rho_{-q-p}\rangle_c$. For a clean band insulator the average $\av{\cdot}$ is normalized over discrete momenta or, in the bulk limit, over the Brillouin torus.

\begin{theorem}\label{th:density}
For a zero-temperature Slater insulator of occupied rank $r$, define
\[
 D(P,Q,R)=r-\tr(PQ+QR+RP)+2\Re\tr(PQR).
\]
Then, including repeated momenta,
\begin{equation}
 \Re S_3(q,p)=\tfrac12\av{D(P_k,P_{k+q},P_{k+q+p})+
                             D(P_k,P_{k+p},P_{k+q+p})}. \label{eq:tri}
\end{equation}
For one filled line $D=\|u_1\wedge u_2\wedge u_3\|^2$, so the real cumulant is nonnegative for every $(q,p)$. It vanishes for every transfer pair if and only if the measured rays span at most two dimensions (all grid rays on a finite torus, or all momenta for a continuous bulk line).
\end{theorem}
\begin{proof}
Use the Slater counting determinant~\cite{klich,sosh} with log generator $\Tr\log[1+P(e^{\sum t_jD_{q_j}}-1)]$, where $q_1=q,q_2=p,q_3=-q-p$. Its third mixed derivative gives
\[
 \Tr P-\sum_{j=1}^3\Tr(PD_{q_j}PD_{-q_j})
 +\Tr(PD_qPD_pPD_{-q-p})+\Tr(PD_pPD_qPD_{-q-p}).
\]
Indeed the linear term gives the three-contact vertex $D_qD_pD_{-q-p}=I$, the quadratic term makes the three pair contractions, and the cubic term has two cyclic orders. In momentum representation shift the dummy $k$ separately in each pair term. Taking the real part and dividing by $N$ gives \eqref{eq:tri}. For rank one the $3$-by-$3$ spinor Gram determinant expands to the stated $D$. If some three occupied rays are independent, take their two successive momentum differences. Positivity of that determinant persists on a neighborhood of the starting point, making the average positive; on a finite grid its positive summand suffices. The converse is immediate.
\end{proof}

\begin{proposition}\label{th:quartic}
For a smooth Bloch projector in two dimensions set $E=I-P$ and $F_S=iS[\partial_xP,\partial_yP]S$, for $S=E,P$. For noncollinear fixed $a,b$ one has
\begin{equation}
 \lim_{t\to0}\frac{\Re S_3(ta,tb)}{t^4(a\wedge b)^2}
 =\tfrac12\av{\tr(F_E^2)-\tr(F_P^2)} .                 \label{eq:quartic}
\end{equation}
At rank one the right side is $\av{\det\mathcal Q}=\av{\det g-\Omega_P^2/4}$ with $g=\Re\mathcal Q$.
\end{proposition}
\begin{proof}
The rank-one expansion follows at once by wedging the base spinor with the two displacements projected orthogonally to it. The two leading tangent displacements in the first triangle are $tw_a$ and $tw_{a+b}$, hence the squared exterior norm is $t^4(a\wedge b)^2\det\mathcal Q$; the other ordering has the same coefficient. Local frames on a finite cover suffice. Generally expand the trace identity
\[
 D=\tr[P(1-Q)P(1-R)P]-\tr[EQERE].
\]
For $Q=P_{k+ta}$, write $B_a=E(\partial_aP)P$. The compressions $P(1-Q)P=t^2B_a^\dagger B_a+O(t^3)$ and $EQE=t^2B_aB_a^\dagger+O(t^3)$ follow by differentiating the projector identity twice (the first derivatives are off-diagonal). At the second displacement $tc$ the quartic coefficient of $D$ is
\[
 \|B_a B_c^\dagger\|_{\rm HS}^2-\|B_a^\dagger B_c\|_{\rm HS}^2 .
\]
In the occupied block the curvature commutator is $i(B_a^\dagger B_c-B_c^\dagger B_a)$, in the empty block $i(B_aB_c^\dagger-B_cB_a^\dagger)$. Squaring and tracing cancels the real parts of the repeated cross squares in their difference, leaving twice the displayed coefficient. Both curvatures scale by $a\wedge c$ relative to the coordinate curvatures. The two ordered triangles use $(a,c)$ and $(b,c)$ with $c=a+b$; their areas have opposite signs but equal squares. Smoothness on the compact torus justifies the averaged limit.
\end{proof}
Figure~\ref{fig:density} compares the two transfer paths with a setting in which even the averaged measurement misses a change of Hall integer.

\plate{density}{An averaged triangle and a local change of orientation}{(a) The solid path adds $q$ first and the dashed path adds $p$ first. Their Gram terms enter \eqref{eq:tri} with equal weights and are averaged over the base point $k$; the drawing is schematic. (b) In the smooth model of Theorem~\ref{th:disks}, the two disks on the momentum torus carry the indicated occupied charges before and after conjugating the second arm. They are drawn schematically, not as a curvature map. All labeled real triangles agree; inversion makes the complex measured cumulants agree as well.}{fig:density}

Particle--hole interchange reverses \eqref{eq:quartic}. The same tracial expansion applies to the \emph{quenched} connected quantum cumulant of an ergodic free-fermion lattice with a covariant Fermi projector whose kernel has a uniform exponential bound, including the disorder parameter: take the trace per cell, average disorder \emph{after} forming connected cumulants, and use $P(q)=D_q P D_{-q}$. Conjugation by $D_q$ preserves the trace per cell; its derivatives are $-i[X_j,P]$. Exponential localization supplies bounded norm derivatives of the translated projector of each required order (by summing polynomially weighted kernels). The contact formula in traces and the block identity therefore give the same curvature difference. No one-ray positivity is inferred in this setting.

For Proposition~\ref{th:four} both product lines have metric $2g_{\rm seed}$, since horizontal variations of the two factors are orthogonal. Their curvatures are $2\Omega_{\rm seed}$ and $0$. Since a two-level spinor has only one complex horizontal direction, $\det g_{\rm seed}=\Omega_{\rm seed}^2/4$. The two quartic coefficients are respectively zero and $\av{\Omega_{\rm seed}^2}>0$. Equivalently at any labeled triangle the difference between opposite- and same-handed Gram determinants is $4(\Im B_{\rm seed})^2$. It has a fixed sign under the average in \eqref{eq:tri}. It is the trivial product band that has the larger long-wavelength signal. A gapless Fermi-sea three-density signal~\cite{tk} (including collinear limits in a Fermi liquid) and the band metric determinant condition~\cite{jmr} involve different parts of this calculation.

\subsection{A local interacting violation}
The sign theorem excludes a particular free-band description, not all states at unit filling. The following example shows the exclusion is attainable without closing the many-body gap. Use three fermion orbitals $c,f,\ell$ at each square-lattice cell and fill $\sqrt{1-\eta}\,c^\dagger+\sqrt\eta\,f^\dagger$ once per cell. Its on-site parent assigns energy $-1$ to the occupied orbital and $+1$ to its orthogonal complement. Measurement of the $f$ flags gives independent Bernoulli variables of mean $\eta$. Call $x$ active if its flag is one and every other flag in the radius-two square $B_2(x)$ (maximum norm) is zero. Controlled on activity, swap the $c$ orbitals at $x+(1,0),x+(2,0)$ with the initially empty $\ell$ orbitals at $x+(2,1),x+(2,-1)$, respectively. These are number-conserving local even gates. Controls involve only $f$ orbitals. Two potentially overlapping data operations are either compatible on disjoint modes or have mutually exclusive controls. Hence the gates commute and a finite coloring gives a finite-depth translation-invariant product unitary. The conjugated local Hamiltonian has the same unique gapped ground state spectrum as its product parent. Its cell occupation statistics are a classical mixture over the orthogonal flag sectors.

Every active center moves the same two charges: the source sites have zero flags and therefore initially contain $c$ fermions, and both destination $\ell$ modes are empty. The positive-exponent Fourier form factor, up to translation, is $s(q)=-1-e^{iq_x}+2e^{iq_x}\cos q_y$. The real part of $s(q)s(p)s(-q-p)$ is $-1/2$ for $q=(\pi/3,0)$ and $p=(0,\pi/3)$. The activity bispectrum $S_3^A$ is real by inversion. Connected correlations of three centers vanish when their radius-two neighborhoods form a disconnected overlap graph, so with the first center fixed only a finite sum is involved. Its sole contribution at first order in $\eta$ comes from three coinciding centers, giving $S_3^A=\eta+O(\eta^2)$. Thus $\Re S_3=-S_3^A/2<0$ for small positive $\eta$. More explicitly a set $J$ of distinct compatible active centers has joint moment
\[
 \eta^{|J|}(1-\eta)^{|\bigcup_{j\in J}B_2(j)|-|J|},
\]
and an incompatible set has moment zero. Repeated indices are reduced by idempotence. Enumerating the two relative centers in $[-8,8]^2$ each, retaining connected triples, and subtracting the three pair-times-single moments and adding twice the product of means gives $-0.00048279283482016374$ per cell at $\eta=10^{-3}$ (rounded from a rational). Without the cleanliness, filling, temperature and vertex assumptions of Theorem~\ref{th:density}, a negative number alone does not identify an interaction.

\section{Orbital-span tests from physical density data}\label{sec:span}
The condition that every ray lies in one fixed orbital plane is stronger than pointwise saturation of the metric inequality. A repeated density momentum can discriminate the two conditions.

\begin{theorem}\label{th:span}
For an analytic filled line on the continuum momentum torus:
\begin{enumerate}
\item If the translation by $q$ has dense orbits, $\Re S_3(q,q)=0$ exactly when the essential orbital dimension is at most two.
\item If the flow in direction $v$ is dense, the same dimension bound holds precisely when the sixth-order coefficient $\lim_{t\to0}t^{-6}\Re S_3(tv,tv)$ vanishes.
\end{enumerate}
\end{theorem}
\begin{proof}
For equal transfers the two paths in \eqref{eq:tri} coincide. A zero average of the nonnegative continuous integrand forces all consecutive triples $P_k,P_{k+q},P_{k+2q}$ to be dependent. Assume the band is nonconstant. The closed coincidence set $P_k=P_{k+q}$ has empty interior: analyticity would otherwise extend equality globally and a dense orbit would force constancy. Baire's theorem gives an orbit avoiding this set and all its integer translates. Adjacent rays along it are independent, so their span plane propagates in both directions along consecutive triples. Continuity and density complete the assertion. Here density is equivalent to $m\cdot q\notin2\pi\Z$ for every nonzero integer vector $m$. Only the empty-interior condition needs analyticity in this argument.

For any smooth local unit frame $u$ and $\partial_v=v\cdot\nabla_k$, Taylor expansion gives
\begin{align}
 u(k)\wedge u(k+tv)\wedge u(k+2tv)
 &= t^3 u\wedge\partial_v u\wedge\partial_v^2u+O(t^4),\notag\\
 \lim_{t\to0}t^{-6}\Re S_3(tv,tv)
 &= \av{\|u\wedge\partial_v u\wedge\partial_v^2u\|^2}.
 \label{eq:sextic}
\end{align}
The wedge norm is gauge independent: derivatives of the phase add only earlier columns. A finite chart cover justifies the integrated limit. For sides $atv,btv$ the multiplier of this coefficient is $[ab(a+b)/2]^2$, from the degree-three Vandermonde factor. Dense flow here means $m\cdot v\ne0$ for nonzero integral $m$. If the band is nonconstant, along any such orbit there is an interval of projective motion, on which $u,\partial_vu$ are independent. If the coefficient vanishes then $\partial_v^2u$ is in their span at each point. The two columns solve a linear first-order system in that interval, leaving their initial plane $V$ fixed. The globally analytic nonnegative function $\tr[(I-\Pi_V)P(k+sv)]$ vanishes there, hence along the whole real orbit. Again continuity gives global containment. A fixed span of dimension at most two plainly implies both zeros. Dense translation at a discrete step and dense continuous flow are different arithmetic hypotheses.
\end{proof}

A rational direction can miss variation transverse to its orbit. On a finite torus the propagation argument is at most orbitwise unless adjacent ranks and coverage are controlled. For the spinor square $u=z\otimes z$ in Proposition~\ref{th:four}, the Vandermonde determinant in binary-quadratic coordinates gives
\[
 D_{123}=2\prod_{i<j}\big(1-|\langle z_i,z_j\rangle|^2\big).
\]
Indeed the determinant of rows $(z_0^2,\sqrt2z_0z_1,z_1^2)$ is $\sqrt2$ times the product of their pairwise spinor determinants, initially on an affine chart and then everywhere. The three small separations $t,t,2t$ in~\eqref{eq:sextic} give $8\av{g_{vv,{\rm seed}}^3}$, positive where the seed varies in direction $v$ on a set of positive measure, although the transverse quartic coefficient vanishes.

There is no uniform floor for the single-step diagnostic at fixed gap. For an integer vector $m\ne0$ the line of $(1,e^{im\cdot k},e^{2im\cdot k})/\sqrt3$ has mean projector $I/3$ and mean leakage $1/3$ outside every plane. Yet its repeated-triangle value, by the ordinary Vandermonde determinant, is
\[
 (64/27)\sin^4(\theta/2)\sin^2\theta,\qquad \theta=m\cdot q .
\]
For a fixed dense translation some nonzero $m$ make this arbitrarily small modulo $2\pi$ in angle. The parent $I-2P$ has a fixed gap and finite but not uniformly bounded hopping range.

\begin{proposition}\label{th:cell}
Let $V$ and $T$ be the variance and third cumulant of the unprojected occupation of one cell for a clean filled line. Write $\delta$ for its optimal mean weight outside a fixed orbital plane. For $V>0$,
\[
                    T/(3V)\le\delta\le T/V.
\]
Both factors are sharp in this spectral class. If $V=0$ the occupied ray is fixed (almost everywhere, and everywhere for continuous bands).
\end{proposition}
\begin{proof}
Write $\lambda_1\ge\lambda_2\ge\cdots\ge0$ for the eigenvalues of the mean projector $M=\av{P_k}$, of sum one (pad with zeros if necessary). The variational principle gives $\delta=\sum_{i>2}\lambda_i$. The determinantal counting law~\cite{hkpv} makes the cell occupation a sum of independent Bernoulli variables with these parameters. Indeed its probability-generating function is $\det[I+(z-1)M]$. Newton's identities give $V=\sum\lambda_i(1-\lambda_i)=2e_2$ and $T=\sum\lambda_i(1-\lambda_i)(1-2\lambda_i)=6e_3$. These cumulants are also the single and double normalized momentum averages of the corresponding connected spectra, with all contact terms included.
Sample $\{i,j\}$ with probability $\lambda_i\lambda_j/e_2$. Its mean excluded mass is $3e_3/e_2=T/V$, at least the optimal excluded mass. Conversely every triple contains a tail index, so $e_3\le\delta e_2$. These give the two bounds; this is the elementary symmetric-polynomial sampling mechanism familiar in low-rank approximation~\cite{gs}. Equal nonzero eigenvalues saturate the upper bound on $\delta$; two positive leading weights and a third tending to zero attain the lower ratio in the limit. The eigenvalues are realizable as the mean of spinors with fixed amplitudes $\sqrt{\lambda_i}$ and distinct Fourier phases. Finally $V=0$ forces one unit eigenvalue and all others zero. This diagnostic need not be well conditioned for small positive $V$.
\end{proof}

\section{Two smooth disks: even the third cumulant can agree}\label{sec:smooth}
\begin{theorem}\label{th:disks}
There are smooth three-orbital Hamiltonians with Chern triples $(2,-1,-1)$ and $(0,-1,1)$, identical energies and all $K_{ab}$, and identical real labeled Bargmann triangles for every choice of bands and momenta. Their complex equal-time scalar third density cumulants agree, in particular at the insulating filling. On any prescribed finite momentum grid with ordinary periodic boundary conditions a pair of finite-range symbols can reproduce all these data exactly there with these same continuum Chern triples, and approximate the continuum occupied pair and real-triangle data arbitrarily well.
\end{theorem}
\begin{proof}
Take disjoint disks of radii below $\pi/2$ centered at $(0,0)$ and $(\pi,0)$. On disk $j$ use $V_j=\Span(e_0,e_j)$, $j=1,2$. In polar coordinates $(r,\phi)$ about its center the first ray is
\[
 u_j=\cos(\theta(r)/2)e_0+
             e^{ih_j\phi}\sin(\theta(r)/2)e_j,\qquad h_j=\pm1 ,
\]
with a smooth decreasing profile equal to $\pi$ near the center and zero in an outer collar. Use its orthogonal line in $V_j$ as band $j$, and keep the spectator coordinate. Outside the disks use the coordinate bands. The projectors are smooth even on the inner disk, where this choice of vector need not be. Assign energies $(-1,0,2)$ everywhere. The curvature integral on disk $j$ is $-(h_j/2)\int_\pi^0\sin\theta\,d\theta=h_j$ and the complement has the opposite charge. Compare $(h_1,h_2)=(1,1),(1,-1)$. The simple coordinate spectrum outside the disks forces a constant commuting matrix to be diagonal, and mixing in both arms forces its diagonal entries equal. These are not constant independent layers.

On each arm the comparison is identity or conjugation. Assign each inactive coordinate ray to a plane containing it, regardless of which disk contains its momentum. Across the two planes the overlap of vectors $a,b$ is $\bar a_0b_0$. Thus all pair moduli agree. Three vectors within one arm have their Bargmann invariant fixed or conjugated; for two in one arm and one in the other the invariant is
\[
 \langle a,a'\rangle\,\overline{a'_0}\,a_0\,|b_0|^2 .
\]
It too is fixed or conjugated, independently of the outside vector's handedness. Coordinate spectators and zero overlaps require no division. This is a geometric instance of a rank-one cross block, related to cut operations in principal-minor equivalence~\cite{cuts}. All linear scalar spectra agree as in Section~\ref{sec:four}. Equation~\eqref{eq:tri} gives equality of the real third cumulants. They need not be real for a general lattice, but here $\diag(1,-1,-1)$ implements inversion on both symbols. Since $\rho_q^\dagger=\rho_{-q}$ and the densities commute, inversion makes $S_3(q,p)$ real. For a general equilibrium quasifree state use its one-body correlation matrix $\sum f_\mu(E_a)P_a$ in the same determinant formula. The weights are real and match, as do the real parts of all one-, two- and three-projector traces. Inversion again gives equality of complex cumulants.

Each occupied family spans $\C^3$ and thus has some positive real density triangles. Every infinitesimal patch is contained in a fixed plane, so its transverse quartic and collinear sextic coefficients vanish. Oriented loops can switch handedness on just one disk. The models are not analytic (they are nonconstant but constant off the disks), and their smooth Fourier tails are superalgebraic, not exponential. No equality of higher cumulants or dynamical third-order probes has been used.

For the grid statement, take any prescribed finite inversion-closed node set $S$ and first approximate each Hermitian symbol uniformly within $\epsilon$ by a Hermitian trigonometric polynomial $G$. Correct the node values with the real cardinal polynomials
\[
  L_s(k)=\prod_{r\in S\setminus\{s\}}
          \frac{\sum_i [1-\cos(k_i-r_i)]}{\sum_i[1-\cos(s_i-r_i)]},
 \qquad G_*=G+\sum_{s\in S}L_s(k)\big[H(s)-G(s)\big].
\]
This matches at every node. Its uniform error is bounded by $\epsilon(1+\sum_s\|L_s\|_\infty)$. Average the symbol with its inversion transform, preserving nodes and the error bound. Fix the grid first, then choose the approximation. Error below half the minimal original band separation gives a uniformly gapped straight-line homotopy. The finite-range symbols retain the continuum integers. On the finite reciprocal group of a periodic torus all vertices of the discrete correlators are nodes, and $k\mapsto-k$ permutes those nodes. The discrete spectra and complex cumulants therefore agree exactly. Interpolation on an arbitrary sampling set does not by itself establish a translation-averaged or inversion-symmetric measurement. A fixed contour for each band and the resolvent identity yield uniform projector convergence. Hence the pair and real-triangle kernels, and the insulating equal-time $S_3$, can be uniformly close even off grid. No exact identity is implied between nodes. For dynamical linear spectra this controls fixed broadened responses or bounded Lipschitz frequency tests at positive temperature or at zero temperature in a common gap, not uniform pointwise errors of delta distributions.
\end{proof}
Three orbitals are minimal for this smooth \emph{complete-pair-kernel} ambiguity by the Bloch-vector argument, not necessarily for data already averaged over $k$. Corollary~\ref{th:three} prohibits an exact analytic continuum version with these same pair data and different Hall magnitudes. A flat nontrivial band in the exact smooth construction and a dispersive finite-range interpolant do not conflict with the finite-range flat-band obstruction~\cite{flat}.

\section{A switching frame and its finite-range leakage}\label{sec:local}
The construction of Section~\ref{sec:smooth} flips an entire unit charge and changes the total by two. We now switch between operations on a seam with a nontrivial line transition. This changes the total by one. Its theorem concerns complete \emph{pair} data, not equality of real labeled triangles or of third cumulants.

\begin{theorem}\label{th:local}
For every $\beta>1$ there exist exactly isospectral three-orbital flat Bloch Hamiltonians of Chern triples $(0,0,0)$ and $(1,0,-1)$, with identical all-band probabilities at all momenta and hopping matrices bounded by
\[
       A\exp[-c|n|/\log^\beta(e+|n|)] .
\]
Their horizontal range is one. For a symmetric buffered family of finite-range regularizations of this frame, let $d_K(R)$ denote the largest absolute probability discrepancy over all bands and both momenta. For all sufficiently large $R$ the norms are at most one, all indirect gaps are at least $1/2$, the Chern triples persist, the Fourier support satisfies $|n_x|\le1$, $|n_y|\le R$, and
\begin{equation}
 \frac{2^{-4R}}{36}\ \le\
 \max_{a,b}\sup_y |\Delta K_{ab,R}((0,y),(\pi,\pi/2))|
 \ \le\ d_K(R)\ \le\ A'e^{-c'R}.                \label{eq:leak}
\end{equation}
The ordered-energy discrepancy obeys the upper bound also. The lower bound is for this family, not an extremum over all pairs of models.
\end{theorem}

\subsection{Exact projectors and the seam}
Let $E_0=\Span(e_1,e_2)$, $Z_0=e_3$, $A_0=(1,i,0)/\sqrt2$ and $B_0=\bar A_0$. Define a real Hilbert--Schmidt isometry $O$ on Hermitian matrices by swapping entries $12,21$ and fixing all others. It is not an algebra map. For a pure projector $P$ the minor $P_{12}P_{33}=P_{13}P_{32}$ shows $OP$ can have rank one only if $P_{33}\Im P_{12}=0$. This condition suffices: if $P_{33}=0$ the line is in $E_0$ and $OP=\bar P$, and if $\Im P_{12}=0$ then $OP=P$. The two operations agree on the common real equator.

Write $x=k_x,y=k_y$ in $[0,2\pi)$ and take a smooth nondecreasing step $S$ on $[0,1]$ constant at $0,1$ on collars and with $S(1-u)=1-S(u)$. Set $t=3\min(y,2\pi-y)/\pi$, and take $\theta=-x$ on the forward half $y\le\pi$, $\theta=0$ on the return. Use the orthonormal pair
\[
 v_g=\cos g\,A_0+e^{i\theta}\sin g\,B_0,\qquad
 w_g=-e^{-i\theta}\sin g\,A_0+\cos g\,B_0 .
\]
On $0\le t\le1$ put $g=(\pi/4)S(t)$ and use the ordered frame $(v_g,w_g,Z_0)$. On $1\le t\le2$ put $b=(\pi/2)S(t-1)$ and $v=v_{\pi/4},w=w_{\pi/4}$, using
\[
 (\cos b\,v+\sin b\, Z_0,\ w,\ -\sin b\,v+\cos b\, Z_0).
\]
On $2\le t\le3$ use $(Z_0,w_g,-v_g)$ with $g=(\pi/4)S(3-t)$. All frames match literally, and at angular changes the endpoint frames are independent of $x$. Let $P_a$ be their column projectors, $H=-P_1+P_3$. At the joining latitude
\[
 v=e^{i\theta/2}\big(\cos(\theta/2),\sin(\theta/2),0\big).
\]
The whole vector is periodic, though the separated half-angle factors need not be. Projectors of the first and third middle columns have real $12$ entry since their first two components are proportional to a real vector, and $P_w$ is also real there. All other columns lie in $E_0$ or on $Z_0$. Thus each $OP_a$ is pure. The Hilbert--Schmidt isometry preserves their orthogonality at equal $k$, making them the complete ordered projectors of $H'=OH$, and the isometry at unequal $k$ preserves every $K_{ab}$.

The original frame trivializes all lines. For the transformed lowest band take $\bar v_g$ on the first strip and the unchanged first column on its exterior. Their seam relation is $\bar v=e^{-i\theta}v$. For connection $i u^\dagger du$ the first-strip potential minus the exterior potential is $d\theta$. Its upper forward boundary runs in decreasing $x$, hence $\int d\theta=+2\pi$. On the return the transition is constant. Stokes' theorem gives $C'_1=1$. The second line has global section $\bar w_g$ ($g=\pi/4$ in the middle); total $c_1=0$ gives $C'_3=-1$. Replacing $-x$ by $-mx$ realizes $(m,0,-m)$, now with horizontal range at most $|m|$. For the disk version take $\theta$ to be the positively oriented polar angle and use the same three pieces at increasing radius, constant near the center and exterior. On the inner disk $i v_g^\dagger d v_g=-\sin^2g\,d\theta$, giving flux $-1/2$ in units of $2\pi$ up to $g=\pi/4$. Conjugation reverses this to $+1/2$. On the middle annulus the first column is unchanged; its connection is $-\tfrac12\cos^2 b\,d\theta$, giving $+1/2$ there in both models. Outside it the first ray is $Z_0$. The signed totals are $0$ and $1$, although the same reference intensity $Z_0^\dagger P_1 Z_0$ rises from zero to one as $\sin^2 b$. The strip version is useful because the angular Fourier harmonics of $H,H'$ are only $0,\pm1$ for $m=1$, as expansion of the projectors shows.

\subsection{An almost-exponential step}
Choose centered uniform interval densities of widths $a_j=a/(j\log^\beta(e+j))$. The widths have finite sum for $\beta>1$ and $a$ can be chosen small enough for nonempty end collars. The convolution of all these densities is the law of an absolutely convergent random sum. Take its centered cumulative distribution as the step on $[0,1]$. Symmetry gives the required reflection. Differentiating $j$ distinct interval densities costs a factor $\prod_{\ell=1}^j 2/a_\ell$ in total variation. Convolving them with the undifferentiated remainder and with the Heaviside function bounds the $j$th derivative of the cumulative; leaving spare interval factors gives continuity. Consequently
\[
 \|S^{(j)}\|_\infty\le C^j j! M_j,\qquad
 M_j=\prod_{\ell=1}^j\log^\beta(e+\ell).
\]
As the successive ratios of $M_j$ increase, $\prod_i M_{j_i}\le M_j$ whenever $\sum_i j_i=j$. The Leibniz rule and expansion of an analytic outer function in powers of increments preserve this bound up to a geometric factor: after division by $j!$, each ordered composition of $j$ contributes at most $C^jM_j$ times a geometric factor in the number of parts; the total number of ordered compositions is at most $2^j$. This covers the trigonometric functions of $S$, their products and affine changes of the strip coordinate. Constant collars justify gluing with the same bounds.

Integrating by parts $j$ times bounds the coefficient at nonzero vertical index $n$ by $A[C j\log^\beta(e+j)/|n|]^j$. Taking $j=\lfloor\epsilon|n|/\log^\beta(e+|n|)\rfloor$ with $\epsilon$ small gives the decay in Theorem~\ref{th:local}. Since horizontal harmonics are bounded, the radial estimate follows after changing constants. One fixed such pair is faster than every fixed stretched exponential $e^{-c_\alpha r^\alpha}$ for $\alpha<1$. Alternatively an ordinary Gevrey step is obtained by normalizing $b(s)=e^{-1/s^{p}}$ for $s>0$, zero otherwise, as $b(s)/(b(s)+b(1-s))$ in the transition. For $p=\alpha/(1-\alpha)$ a Cauchy disk of radius proportional to $s$ bounds $|b^{(j)}|$ by $j!(c s)^{-j}e^{-c'/s^p}$. Optimizing in $s$ gives Gevrey order $1/\alpha$. The same integration-by-parts argument then gives stretched-exponential hopping. Direct Fourier truncation of the exact almost-exponential model itself also gives almost-exponentially convergent projectors, after absorbing the tail sum and using its uniform gap.

Almost-exponential cutoffs in lattice problems have prior use in spectral flow~\cite{spectral}. The open plateau of this example prevents its extension to $0<\beta\le1$: $\Im H_{12}(0,y)$ vanishes on a middle interval but is nonzero near $y=0$. For the hypothesized Fourier bound the periodic open-set uniqueness criterion of Bhowmik, Ray and Sen~\cite[Thm.~2.7(a) of Bhowmik et al.]{ingham} applies because $\sum_{n\ge2}(n/\log^\beta n)/n^2$ diverges. More simply, analyticity would force one of the two factors $P_{33}$ and $\Im P_{12}$ to vanish identically if their product vanished everywhere on the connected torus. These restrictions concern this switching mechanism, not a classification of every nonanalytic quasianalytic band.

\subsection{Buffered smoothing: an upper bound for the data}
Convolve $H,H'$ in $y$ with the normalized positive kernel $B_R=c_R\cos^{2R}(y/2)$ in normalized Haar measure, giving $F$ and $F'=OF$. The degree is $R$ and $c_R=4^R/\binom{2R}{R}=O(\sqrt R)$. Positivity bounds each operator norm by one since it bounds each independent average. The family is a uniform approximate identity on continuous functions. Both smoothed symbols eventually lie within $1/4$ of their own flat symbols, so all global band windows are separated by $1/2$ and straight-line homotopies preserve both Chern triples. This convergence by itself need not be exponential.

For fixed $x$, every $y$ has a neighborhood of uniform radius $\delta>0$ in which $H$ belongs to the Hermitian part of \emph{one} of two block algebras. On $E_0\oplus\C Z_0$ the map $O$ is entrywise conjugation on Hermitian block-diagonal matrices and intertwines real spectral calculus. On $\Span(v,Z_0)\oplus\C w$ it is the identity there: the $12$ entries of the $v$ and $w$ diagonal terms are real, and cross terms with $Z_0$ have zero $12$ entry. The middle algebra uses the fixed angle for that $x$ and that half. Constancy on transition collars gives a common radius across neighboring pieces, with end seams covered by the $E_0$-block pieces. No one algebra works globally.

At $(x,y)$ let $A$ denote the part of the convolution over $|s|<\delta$, without renormalization. Its omitted tail and the tail for $OA$ are bounded in operator norm by $T_R=O(\sqrt R\cos^{2R}(\delta/2))$. The matrices $A,OA$ have equal ordered eigenvalues and exactly intertwined projectors, by the local algebra. Eventually they and their respective smoothed symbols lie inside disjoint fixed spectral contours about $-1,0,1$. The resolvent identity on these circles bounds the projector errors by $C T_R$, also in Hilbert--Schmidt norm in fixed dimension three. Using $O$ as an isometry in that norm gives
\[
 \sup_{k,a}\|P'_{a,R}(k)-O P_{a,R}(k)\|_{\rm HS}\le C' T_R .
\]
Cauchy--Schwarz and unit Hilbert--Schmidt norm for a pure projector give $d_K(R)\le 2C'T_R$. Weyl's inequality bounds the energy discrepancy by $2T_R$. These are exponentially small \emph{mutual} data discrepancies, not an exponential convergence rate for the individual Hamiltonians to their flat parents.

\subsection{An anchored lower witness in probabilities alone}
Fix $k=(0,y)$ and $q_*=(\pi,\pi/2)$. On $x=0$ the two middle frames have $v=e_1$ so $H_{23}=0$ and $H_{13}$ is real; this also holds on the other pieces and survives convolution. Hence $F'(k)=\bar F(k)$ and the spectra agree on the entire line. At fixed $x$ the reflection $y\mapsto\pi-y$ modulo $2\pi$ exchanges the inner and outer terms $P_{Z_0}-P_{v_g}$ with their negatives at equal $g$. Within the middle pieces $\Im H_{12}=0$. Hence $\Im H_{12}$ is odd under reflection and the even convolution preserves its zero at $q_*$. Thus $F'(q_*)=F(q_*)$, also with equal spectra.

Define $f(y)=\Im F_{12}(0,y)$, $g(y)=F_{13}(0,y)$ and $h_*=\Im F_{23}(q_*)$. The source values satisfy $|\Im H_{12}(0,0)|=1/2$, $H_{13}(0,\pi/2)=-1$ and $H_{23}(q_*)=-i$, using $S(1/2)=1/2$. Uniform convergence gives $\|f\|_\infty\ge1/4$, $\|g\|_\infty\ge1/2$ and $|h_*|\ge1/2$ eventually. Multiplication failure provides our witness. Indeed $F'(k)^2-O(F(k)^2)$ has only the $23$ and $32$ entries nonzero, the former equal to $2ifg$. Using $O$-invariance of the real trace pairing gives
\begin{align*}
 \Delta M(y)&=\tr[F'(k)^2F'(q_*)-F(k)^2F(q_*)]=4f(y)g(y)h_*\\
 &=\sum_{a,b}\lambda_a(k)^2\lambda_b(q_*)
      \big[K'_{ab,R}(k,q_*)-K_{ab,R}(k,q_*)\big] ,
\end{align*}
where the eigenvalues used in both terms are identical at these two endpoints. Norm at most one bounds $|\Delta M|$ by nine times the largest anchored probability difference.

For a nonzero polynomial $p(z)=a\prod(z-\zeta)$, its Mahler measure $M(p)=|a|\prod\max(1,|\zeta|)$ satisfies $M(p)\le\|p\|_\infty\le2^{\deg p}M(p)$ on the unit circle, by the mean logarithm formula and the pointwise triangle inequality. Multiplication by $z^R$ turns $f,g$ into ordinary polynomials of degrees $\le2R$ without changing moduli. Factor-versus-product norm bounds of this type are classical~\cite{mahler}. Multiplicativity now gives $\|fg\|_\infty\ge2^{-4R}\|f\|_\infty\|g\|_\infty$. Substituting the amplitude bounds yields \eqref{eq:leak}. This completes Theorem~\ref{th:local}. The witness applies to other degree-$R$ pairs only when the stated line, anchor, symmetry or equivalent spectral conditions, and amplitude bounds are retained. For fixed dimension, range, norm bound and positive gap, compactness of the bounded Fourier coefficients and continuity of the Chern class in a gap imply a positive separation of opposite-parity data using Theorem~\ref{th:row}. This does not identify a universal optimal dependence on range.

\section{Checks and limits of interpretation}
The proofs above apply under the regularity stated in each result. The following finite numerical and symbolic controls test particular examples, not the continuum claims. In Theorem~\ref{th:rigidity}, the row $(1,0,0,1)$ on $X_0^3+X_1^3+X_2^3-X_3^3=0$ cuts the smooth curve $2X_0^3+X_1^3+X_2^3=0$. The restriction of $w^2=X_1X_2$ branches simply at three points with $X_0=1,X_1=0,X_2\ne0$, so is not a square in the section's function field. This illustrates why a nontrivial double cover need not disconnect a row slice. In Proposition~\ref{th:sharp}, for $b=2,3,4$ the matrix of eighty sampled ray representatives in each model had numerical rank $2b$; maximal sampled differences in squared Gram entries were below $1.2\times 10^{-15}$. Lattice-link Chern sums~\cite{fhs} on $17^2$ and $31^2$ meshes both gave $(2,0)$. The dimensions of the algebraic closures were proved, not estimated from these samples.

For the strip pair a $48\times768$ mesh and $6{,}000$ momentum pairs gave the results in Figure~\ref{fig:leakage} and its table, checking all nine band pairs at each pair of points. The step was a buffered Gevrey step rather than a numerical approximation of the infinite convolution. The maximum anchored discrepancy was evaluated on all $768$ points of the line. The spectral-moment identity had absolute residual below $1.3\times 10^{-15}$ throughout the tested degrees.
The tabulated sample of unanchored pairs and the anchored line are different subsets; neither sampled maximum is asserted to equal $d_K(R)$.

\par\noindent\begin{minipage}{\linewidth}\centering
\makeatletter\def\@captype{figure}\makeatother
\includegraphics[width=.985\linewidth]{figures/leakage.pdf}
\caption{\small\textbf{Probability leakage is visible on one anchored line.} For each vertical degree the left panel takes the largest $|\Delta K_{ab,R}|$ over all ordered band pairs and the 768 sampled line points at fixed anchor $(\pi,\pi/2)$. The right panel gives the minimum direct gap sampled over both models. Both panels use the same buffered strip control; markers are raw samples, not a rate fit or bounds on unsampled points. The gap in the right panel is not a measurement of the indirect gap in Theorem~\ref{th:local}.}\label{fig:leakage}

\begin{center}\small
\begin{tabular}{rrrr}
\toprule
$R$ & Sampled min. direct gap & Sampled pair discrepancy & Anchored discrepancy\\
\midrule
$16$&$0.2636911$&$1.24234\times 10^{-2}$&$1.27006\times 10^{-2}$\\
$32$&$0.3609343$&$1.84191\times 10^{-3}$&$2.02729\times 10^{-3}$\\
$64$&$0.4827228$&$9.52053\times 10^{-5}$&$1.1201\times 10^{-4}$\\
$128$&$0.6199833$&$8.64266\times 10^{-7}$&$1.06767\times 10^{-6}$\\
$256$&$0.7515180$&$5.29305\times 10^{-10}$&$6.91024\times 10^{-10}$\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}\par\medskip

For the two-disk construction a $43^2$ grid reproduced both Chern triples. Over all nine band pairs on $180$ sampled momenta the largest probability difference was below $4.5\times 10^{-16}$. The real parts of $40{,}000$ sampled occupied triangles agreed. Oriented loops in the two disks instead had imaginary parts approximately $(0.19695,0.19695)$ and $(0.19695,-0.19695)$ in the respective models. Sixty-four direct complex contact-plus-exchange averages differed by less than $10^{-15}$. A separate four-cell, three-orbital example with $495$ four-particle configurations gave the repeated-triangle value $16/27$ by direct Fock enumeration. For an independent rank-two projector surface in five orbitals the scaled transverse values $0.013679$ and $0.013723$ at steps $0.00625$ and $0.003125$ approached the predicted $0.013767$.

These comparisons do not infer a continuum Chern class from noisy overlap data. The one-row classification allows a varying output dimension; the three-orbital theorem caps both dimensions. A smooth model may switch orientation between disjoint sets in momentum space where an analytic one cannot. Exact matching on a fixed finite grid is stronger there than a uniform error estimate, but gives no exact equality at nonsampled points. Finally, neither the successful third cumulant in the four-orbital calibration nor its failure on the two smooth disks establishes what all averaged analytic charge spectra decide about the Hall integer. The stability of inference with fixed physical range, a prescribed gap and experimental errors remains a separate problem.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, developed the research and validation methods, and oversaw the work. Astra 6.2 assisted with derivations, literature analysis, critique and manuscript preparation. Gemini Neon High reviewed the manuscript and figures. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}